\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}%
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact jump locality in KMS-symmetric Ising dynamics: sharp support thresholds and covariance separation},pdfauthor={Mark Gladden},pdfsubject={Exact KMS-symmetric jump support and covariance separation}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\ad}{ad}

\newcommand{\C}{\mathbb C}

\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cW}{\mathcal W}

\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\title{Exact jump locality in KMS-symmetric Ising dynamics:\\sharp support thresholds and covariance separation}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}

\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
Exact thermal reversibility constrains the tensor support of quantum jump operators. For an open transverse-field Ising chain of $N$ spins with arbitrary nonzero real fields and bonds, we prove that the smallest interval range admitting nonzero Kubo--Martin--Schwinger (KMS) symmetric dynamics is $R_{\min}=\lfloor N/2\rfloor+1$ at every finite positive inverse temperature. Below this range, all jumps are scalar, including arbitrary nonlinear spin jumps; the coherent term is unrestricted throughout. At the threshold, one boundary-supported jump obtained by spectral interpolation admits a primitive KMS-symmetric completion. The same imaginary-time support geometry also governs correction to exact balance. For four uniformly coupled spins and every $\beta\in[1/5,1/2]$, a unit-noise left-three-spin jump covariance has Frobenius reversal defect at most $3/200$, minimum trace-norm distance one from the exact endpoint covariance cone, and distance at least $\sqrt3$ from its unit-noise slice. The comparison permits nonlinear and mixed-parity endpoint jumps. An exactly invariant global unit-noise covariance lies within $1/100$. Rational interval certificates prove these uniform bounds. The example establishes a large correction cost under exact support constraints at the displayed defect scale; it does not exclude parameter-dependent repair estimates or approximate Gibbs preparation.
\end{abstract}
\vspace{0.6em}}]

\section{Introduction}\label{sec:intro}
How many consecutive spins must one dissipative jump address if the complete dynamics is exactly reversible with respect to an interacting Gibbs state? This question concerns the support of the effective jump operator, including every nonzero tail. It differs from the locality of the Hamiltonian, the locality of a bare system--bath coupling, and the accuracy of a truncated thermalization algorithm.

We answer two questions for an open transverse-field Ising chain. First, Theorem~\ref{threshold_thm_sharp} determines the exact interval range at which nonzero KMS-symmetric dynamics becomes possible, and constructs a primitive realization at that range. Its lower bound covers every spin operator, not only linear fermionic jumps. Second, Theorem~\ref{thm:fourspin} shows that, even at an allowed range, a small reversal defect can coexist with a large distance to the exact endpoint covariance cone. Allowing a small global tail removes that separation.

The common mechanism is a boundary leakage map for imaginary-time evolution. Nonzero minors of a path exponential control its rank and thus the existence of exactly supported reversible directions. Its row space can nevertheless exclude a large component of an almost-reversible local jump. Rank and metric conditioning therefore answer different questions about the same support constraint. The explicit construction and proofs below make this distinction quantitative.

Johnson, Ticozzi, and Viola formulated general criteria for frustration-free quasi-local stabilization of mixed states~\cite{johnson2016}. Their transverse-field Ising examples in Sec.~5.4.2 identified a dependence on neighborhood size and suggested extensive neighborhoods. This is the closest model-level antecedent. Their constrained objects are complete neighborhood Liouvillians, each preserving the target. Here each jump must be interval supported, symmetry is imposed on the total generator, and its coherent term is unrestricted. For example, their numerical five-spin tests called for four-body neighborhood Liouvillians, while our five-spin construction uses a three-spin jump with unrestricted coherent completion. These are different optimization classes, not conflicting thresholds.

The structural inputs are established. Fagnola and Umanit\`a characterize KMS-symmetric generators through a collective thermal-reversal relation among noise operators~\cite[Theorem~18]{fagnola2010}. Ding, Li, and Lin give a self-dual-jump representation and explicit coherent completion~\cite[Theorem~10]{ding2025}. The spatial input is strict total positivity of a path exponential, a classical result of Schwarz~\cite[Sec.~3]{schwarz1970}. The model-specific argument combines these inputs with Jordan--Wigner support, an exponential-polynomial interpolation, and a fixed-algebra proof of primitivity.

The four-spin comparison uses positivity and preservation of Majorana degree to constrain \emph{all} endpoint covariances, including nonlinear and mixed-parity noise. The witness measures a finite correction cost in jump-covariance norms. It is neither a stationary-state error estimate nor an assertion that every fixed-parameter repair bound fails.

These conclusions are compatible with quasi-local quantum Gibbs samplers. Chen, Kastoryano, and Gily\'en construct exactly balanced samplers with decaying spatial tails~\cite{chen2025exact}. Chen \emph{et al.}'s thermal-simulation paper explicitly distinguishes quasi-locality from preservation of exact balance after spatial truncation~\cite[Methods, ``Quasi-locality'']{chen2025thermal}. Ding, Li, and Lin provide finite-jump constructions~\cite{ding2025}; Scandi and Alhambra derive quasi-local KMS dynamics from a microscopic setting~\cite{scandi2025}. Bergamaschi and Chen establish a system-size independent gap for a family of quasi-local one-dimensional Gibbs samplers at all finite temperatures~\cite{bergamaschi2026}. These results permit effective jumps with spatial tails.

Section~\ref{sec:model} fixes the generator class and norms. Section~\ref{sec:threshold} states the exact threshold, including its all-temperature primitive realization, proved in Appendix~\ref{app:threshold-proof}. Section~\ref{sec:finite-endpoint} gives the four-spin covariance separation and its interval certificate. Section~\ref{sec:discussion} states the implications and boundaries. The companion deferred-findings note preserves additional retained results without making them prerequisites for the paper.

\section{Model and thermal reversal}\label{sec:model}
Let $N\ge1$ be an integer and $\mathcal H_N=(\C^2)^{\otimes N}$, with sites numbered $1,\ldots,N$, and let
\begin{equation}\label{eq:model-H}
\begin{aligned}
H_N&=\sum_{j=1}^{N}h_jZ_j+\sum_{j=1}^{N-1}J_jX_jX_{j+1},\\
\rho_\beta&=\frac{e^{-\beta H_N}}{\Tr(e^{-\beta H_N})},\qquad 0<\beta<\infty.
\end{aligned}
\end{equation}
The fields $h_j$ and bonds $J_j$ are real and nonzero. They need not have the same sign or magnitude. The chain is open. Its Gibbs state is faithful at every temperature considered here.

In the Heisenberg picture, a generator has the form
\begin{equation}\label{eq:model-L}
\begin{aligned}
\cL(A)&=i[G,A]+\sum_\alpha\mathcal D_{L_\alpha}(A),\\
\mathcal D_L(A)&=L^\dagger A L-\tfrac12\{L^\dagger L,A\},
\end{aligned}
\end{equation}
where $G=G^\dagger$ and the jump family is finite. All statements are finite dimensional. The KMS inner product and adjoint are
\begin{equation}\label{eq:model-kms}
\begin{aligned}
\ip{A}{B}_\rho&=\Tr(\rho^{1/2}A^\dagger\rho^{1/2}B),\\
\cL^\sharp(A)&=\rho^{-1/2}\cL_*(\rho^{1/2}A\rho^{1/2})\rho^{-1/2}.
\end{aligned}
\end{equation}
We impose \emph{strict KMS symmetry}, $\cL=\cL^\sharp$. Unitality then implies $\cL_*(\rho)=0$. The convention allowing $\cL-\cL^\sharp$ to be a derivation is different~\cite{fagnola2010}; our zero-generator conclusion uses strict symmetry.

For an interval $X$, write $\cA_X$ for its full tensor-supported spin algebra, with identity on the complement. For an integer $1\le R\le N$, a representation has jump range at most $R$ when each $L_\alpha$ lies in some $\cA_{X_\alpha}$ with $|X_\alpha|\le R$. Different jumps may use different intervals. A sum of short strings need not itself have short tensor support. Accordingly, the auxiliary space
\begin{equation}\label{eq:WR}
\cW_R=\operatorname{span}_{\C}\{\cA_X: X\text{ an interval},\ |X|\le R\}
\end{equation}
is larger than the set of admissible individual jumps.

The target Hamiltonian $H_N$ determines $\rho_\beta$; $G$ is a separate design variable and the \emph{entire} coherent term in \eqref{eq:model-L}. Its support and norm are unrestricted. The construction does not prescribe $G=H_N$ plus a local correction. Thus the upper bound concerns jump support and need not yield a fully boundary-local master equation. Write $T_s=e^{s\cL}$ for the Heisenberg semigroup. We call the dynamics primitive if its state semigroup converges from every initial state to the unique faithful state $\rho_\beta$.

Define the antilinear thermal reversal
\begin{equation}\label{eq:jdef}
j_\beta(A)=\rho_\beta^{1/2}A^\dagger\rho_\beta^{-1/2}.
\end{equation}
It satisfies $j_\beta^2=I$ and preserves ordinary trace centering. It is generally not antiunitary for the normalized Hilbert--Schmidt inner product
\begin{equation}\label{eq:hs}
\ip{A}{B}_2=2^{-N}\Tr(A^\dagger B).
\end{equation}
After removing scalar parts from the jumps and adjusting $G$, their positive noise covariance is
\begin{equation}\label{eq:covariance}
\begin{aligned}
W&=\sum_\alpha|L_\alpha\rangle\langle L_\alpha|,\\
\nu&=\Tr W=2^{-N}\sum_\alpha\Tr(L_\alpha^\dagger L_\alpha).
\end{aligned}
\end{equation}
This is a \emph{jump covariance}, a positive matrix on the centered operator Hilbert space with metric \eqref{eq:hs}; it is not a spin-state or two-point fermionic covariance. Its trace $\nu$ is total centered noise. In particular, coordinate trace in a nonorthogonal frame is not the noise normalization. For matrices acting on this operator Hilbert space, we use
\begin{equation}\label{eq:covariance-norms}
\|X\|_F=\sqrt{\Tr(X^\dagger X)},\qquad
\|X\|_1=\Tr\sqrt{X^\dagger X}.
\end{equation}
These are covariance norms, using an orthonormal operator basis.

The centered covariance is unchanged by noise isometries and scalar gauge changes. One can recover it, up to the fixed dagger convention, by compressing the normalized Choi matrix away from the identity vector. Thermal reversal acts as $z\mapsto J_\beta\overline z$ in an orthonormal operator basis, and on covariances as
\begin{equation}\label{eq:Jcov}
\mathcal J_\beta(W)=J_\beta\overline WJ_\beta^\dagger.
\end{equation}
Strict KMS symmetry implies $W=\mathcal J_\beta(W)$, hence
\begin{equation}\label{eq:rangeinvariance}
j_\beta(\ran W)=\ran W.
\end{equation}
This is the covariance form of the noise-space relation in Ref.~\cite{fagnola2010}. For clarity, the Choi compression removes the coherent and anticommutator terms because each has an identity vector on one side. It leaves a sum of positive rank-one jump terms. Equal compressed matrices for $\cL$ and $\cL^\sharp$ give \eqref{eq:Jcov} and \eqref{eq:rangeinvariance}. Balance is therefore a condition on the complete noise space; it does not require the originally displayed jumps, or endpoint reservoirs separately, to be self-dual.

Conversely, an invariant positive covariance admits a KMS-symmetric coherent completion. For any realizing centered jumps, covariance invariance makes the gain map $A\mapsto\sum_\alpha L_\alpha^\dagger A L_\alpha$ KMS self-adjoint. Set $D_W=\sum_\alpha L_\alpha^\dagger L_\alpha$ and use the established completion~\cite{ding2025}
\begin{equation}\label{eq:collective-completion}
G_W=\frac{i}{2}\tanh\!\left(\frac{\beta}{4}\ad_{H_N}\right)(D_W).
\end{equation}
It solves the Sylvester relation in \eqref{threshold_sylvester}, with $D_L$ replaced by $D_W$. Thus the endpoint-local decomposition may be kept: separate self-duality of its jumps is unnecessary. This establishes the connection between exact covariance cones and admissible dynamics used in Section~\ref{sec:finite-endpoint}.


\section{The exact support threshold}\label{sec:threshold}\label{threshold_section}
Write $H=H_N$ for the chain in \eqref{eq:model-H}. Define $R_{\rm noise}$ as the smallest maximum jump range of a nonzero strictly KMS-symmetric generator in \eqref{eq:model-L}, and $R_{\rm primitive}$ similarly with convergence from every state to $\rho_\beta$ required. Both definitions leave the actual coherent term $G$ unrestricted.

\begin{theorem}[Sharp support threshold]\label{threshold_thm_sharp}
For \eqref{eq:model-H} at every finite positive inverse temperature,
\begin{equation}\label{threshold_equality}
 R_{\rm noise}(N,\beta)=R_{\rm primitive}(N,\beta)
      =\lfloor N/2\rfloor+1.
\end{equation}
If $N\ge2R$, every strictly KMS-symmetric generator with an interval-$R$
jump representation is zero. Conversely, a single jump supported on the
first $\lfloor N/2\rfloor+1$ spins has a strictly KMS-symmetric primitive
completion.
\end{theorem}
Figure~\ref{fig:support-geometry} illustrates the two support classes.
The lower statement permits arbitrary nonlinear spin jumps and imposes
symmetry only on the total generator. The upper statement establishes
finite-size primitive existence; it supplies no size-uniform relaxation
rate or locality bound for $G$. Primitivity is attained by the specified
interpolating jump in Appendix~\ref{app:threshold-proof}; arbitrary baths at the same range need not be
primitive.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/figure1_support_geometry.pdf}
  \caption{Noise-support geometry. (a) The sharp threshold illustrated for
  an eight-spin connected Ising path, with nonzero couplings and finite
  $\beta>0$: exact KMS symmetry forces every centered jump supported in an
  interval of at most four sites to vanish. At five sites, a single endpoint
  jump admits a primitive exactly KMS-symmetric completion. The coherent term
  $G$ is unrestricted and may act on the entire chain; the threshold concerns
  jump support. (b) The four-spin comparison class consists of positive
  covariances admitting jumps supported in $[1,3]$ or $[2,4]$, with exact
  reversal imposed on their total covariance. The shaded sites form the
  endpoint overlap. Nonlinear and mixed-parity jumps are allowed.}
  \label{fig:support-geometry}
\end{figure*}

The complete support obstruction, interpolation construction, and fixed-algebra proof are given in Appendix~\ref{app:threshold-proof}.

\section{Four-spin covariance separation at the threshold}
\label{sec:finite-endpoint}

For four spins, Theorem~\ref{threshold_thm_sharp} gives a primitive KMS-symmetric generator with jump range three. We now ask how closely a nearly invariant covariance of that range can approach the exactly invariant endpoint class. The result below separates the reversal defect from the required correction on a fixed temperature interval. Its comparison cone is nontrivial, and an explicit small correction with global support shows the role of the support constraint.

Specialize \eqref{eq:model-H} to $N=4$, with all fields and bonds equal to one (fixing the energy unit):
\begin{equation}\label{eq:fourspin-H}
 H=-i\sum_{j=1}^{7}\gamma_j\gamma_{j+1}
   =\sum_{s=1}^{4}Z_s+\sum_{s=1}^{3}X_sX_{s+1}.
\end{equation}
The Majoranas and spin indices retain the one-based convention of Appendix~\ref{app:threshold-proof}.
The centered operator space now has dimension $255$ and metric
$\langle A,B\rangle_2=\operatorname{Tr}(A^\dagger B)/16$.
Thus $|L\rangle\langle L|$ has covariance trace
$\operatorname{Tr}(L^\dagger L)/16$, in the conventions of
\eqref{eq:covariance}--\eqref{eq:Jcov}.

Let $\mathcal C_{\mathrm{end}}(\beta)$ be the cone of positive covariances $V$ satisfying $\mathcal J_\beta(V)=V$ and admitting a positive decomposition into centered jumps each supported on spins $1,2,3$ or on spins $2,3,4$. Comparison families may contain arbitrary nonlinear, mixed-grade, and mixed-parity jumps, with unrestricted covariance rank and finite Kraus count. Global covariance invariance is required; separate reversibility of the two endpoint contributions is not. Thus this is an exact endpoint covariance cone, not an ansatz restricted to linear fermionic noise.

\subsection{Witness and quantitative statement}

We first construct an exactly self-dual degree-one jump, then delete its only coefficient outside the left endpoint. Let $A_8$ be the adjacency matrix of the path on $\{1,\ldots,8\}$ and put
\begin{equation}\label{eq:fourspin-graph}
 \begin{aligned}
 D&=\operatorname{diag}(1,-1,1,-1,1,-1,1,-1),\\
 E&=e^{\beta A_8},\qquad F=\tanh(\beta A_8/2),\qquad a=e_5,\\
 u&=(I+F)a,\qquad h=u_8,\qquad v=u-he_8.
 \end{aligned}
\end{equation}
The identities proved in Appendix~\ref{app:fourspin-proof} give $EDu=u$ and $u_7=0$. Thus the fifth-coordinate seed leaves only the eighth coefficient outside the first three spins; $v$ removes this tail. In the orthonormal physical gauge $B_j=(-i)^{j-1}\gamma_j$, define
\begin{equation}\label{eq:fourspin-witness}
 L_\beta=\frac{\sum_{j=1}^{8}v_j B_j}{\|v\|_2},
 \qquad W_\beta=|L_\beta\rangle\langle L_\beta|.
\end{equation}

\begin{theorem}[Exact endpoint separation on a fixed interval]
\label{thm:fourspin}
For every $\beta\in[1/5,1/2]$, $L_\beta$ is centered, supported on the first three spins, and has actual noise one. Moreover,
\begin{align}
 \|W_\beta-\mathcal J_\beta(W_\beta)\|_F&\le\frac{3}{200},\label{eq:fourspin-defect}\\
 \inf_{V\in\mathcal C_{\mathrm{end}}(\beta)}\|W_\beta-V\|_1&=1,\label{eq:fourspin-distance}\\
 \inf_{\substack{V\in\mathcal C_{\mathrm{end}}(\beta)\\ \operatorname{Tr}V=1}}
 \|W_\beta-V\|_1&\ge\sqrt{3}.\label{eq:fourspin-fixed-noise}
\end{align}
The minimum in \eqref{eq:fourspin-distance} is attained uniquely by zero, and the trace-one comparison class in \eqref{eq:fourspin-fixed-noise} is nonempty. There is also an exactly invariant covariance $W_{\mathrm g}$ of trace one, allowed global support, for which
\begin{equation}\label{eq:fourspin-global}
 \|W_\beta-W_{\mathrm g}\|_1\le\frac{1}{100}.
\end{equation}
The interval estimates are computer assisted; their formal-verification boundary is specified in Section~\ref{sec:verification}.
\end{theorem}

This is a separation at a fixed defect scale. It does not assert failure of continuity at a fixed Hamiltonian and positive temperature: the retained parameter-dependent repair bound discussed in Section~\ref{sec:discussion} is compatible with these estimates. The trace norms are covariance norms, with no factor $1/2$; they are not distances between physical states. Equation~\eqref{eq:fourspin-global} shows that permitting a small global tail changes the correction problem. No stationary-state error or mixing-time bound follows from the theorem.

The complete annihilator argument, distance estimates, and rational certificate specification are given in Appendix~\ref{app:fourspin-proof}.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/figure2_interval_bounds.pdf}
  \caption{Certified enclosures for the four-spin witness throughout
  $\beta\in[1/5,1/2]$. Each trace displays the retained dyadic interval bound
  on every one of the $600$ closed cells of width $1/2000$; the traces are
  not sampled-value estimates. (a) An upper enclosure for
  $\|W_\beta-\mathcal J_\beta(W_\beta)\|_{\mathrm F}$, below $3/200$.
  (b) The lower enclosure $2\sqrt{\ell_{\mathrm{lower}}}$ for the trace-norm
  distance from $W_\beta$ to the trace-one exactly reversible endpoint
  class, above $\sqrt{3}$. This is a lower bound, not an assertion of the
  exact distance. (c) An upper enclosure for the trace-norm distance to the
  explicitly constructed global exactly reversible rank-one covariance,
  below $1/100$. Covariances act on the operator Hilbert space with inner
  product $\operatorname{tr}(A^*B)/16$; both distance panels use the full
  covariance trace norm, without a factor $1/2$. For unit-noise positive
  covariances this distance lies in $[0,2]$. The three panels use
  different vertical scales. Exact rational bounds and the plotting source
  are supplied with the manuscript.}
  \label{fig:interval-bounds}
\end{figure*}

\section{Implications and boundaries}\label{sec:discussion}
The threshold theorem and the four-spin example separate existence from correction within an exact support class. The lower threshold applies to arbitrary nonlinear spin jumps, while attainability needs only one carefully chosen linear Majorana jump. Such a jump is a sum of Jordan--Wigner strings and can have extensive spin support. The four-spin witness lies at the attainable range $R=3$, where exact primitive completions already exist.

The distinction is quantitative. Theorem~\ref{thm:fourspin} does not imply failure of a fixed-parameter repair bound. The supplementary repair derivation treats $N=2p$ and endpoint range $R=3p/2$ for positive even $p$, including this four-spin model at $p=2$. For each positive covariance $W$ admitting an endpoint-local jump decomposition, with $\nu=\Tr W$, it gives an exactly invariant endpoint covariance $\widehat W$ of the same noise satisfying
\begin{equation}\label{eq:fixed-parameter-context}
\begin{aligned}
\varepsilon(W)&=\|W-\mathcal J_\beta(W)\|_F,\\
\|W-\widehat W\|_1&\le\min\{2\nu,\,2C\varepsilon(W)\}.
\end{aligned}
\end{equation}
Here $C<\infty$ depends on the fixed size, couplings, and temperature; the construction may change the reservoir assignment and jump count. Its proof and scope are retained in the supplementary repair note. The finite separation shows why a small residual alone cannot promise a small correction with a moderate prefactor. The high-temperature hierarchy in the deferred findings is a separate limiting statement, not a consequence of the fixed-interval certificate.

The assumptions are substantive. At $\beta=0$, thermal reversal becomes dagger and one-site depolarizing dynamics is available. A zero field or bond can break the irreducible Majorana path. The primitive construction provides a positive gap for each fixed finite instance, but no useful gap lower bound or preparation-time estimate. The covariance norms in Theorem~\ref{thm:fourspin} are not state-error or mixing-time bounds. Its explicit small global correction shows how approximate locality can evade the exact support constraint.

Carlen, Huse, and Lebowitz prove a complementary boundary-driven no-go theorem~\cite{carlen2024}: under their ergodicity and support assumptions, a stationary state commuting with the physical Hamiltonian must factor across boundary and bulk. Their boundary dissipator includes a boundary-supported coherent correction. Our completed generator need not have that support structure or a coherent part commuting with the target. More generally, stationary-state engineering permits coherent--dissipative cancellation~\cite{guo2025}; stationarity alone is weaker than the strict KMS symmetry used here.

Dark-mode classifications, restricted relaxation costs, full endpoint cone classifications, and the high-temperature repair hierarchy remain in the deferred-findings supplement with their assumptions and proof locations. They are not needed for either main theorem. Natural next questions concern support constraints on the entire coherent completion, useful relaxation bounds for the primitive construction, and stability as exact support is relaxed.

\section{Verification and reproducibility}\label{sec:verification}
Theorem~\ref{threshold_thm_sharp} is proved analytically in Appendix~\ref{app:threshold-proof}, including all-temperature interpolation and primitivity. Theorem~\ref{thm:fourspin} combines an analytic full-spin support argument with rational interval arithmetic for three scalar inequalities. Appendix~\ref{app:fourspin-proof} states the remainder bounds and acceptance thresholds. The supplied AI review records replays of both rational implementations, the finite Pauli audit, and the direct tensor reconstruction from unchanged sources. The final publication build did not rerun them. The independent implementations corroborate the same mathematical reduction; they do not constitute independent proofs of that reduction.

The supplied Lean companions are external supplier evidence with a narrower, separate scope; no locally canonical formal acceptance is claimed. They establish finite covariance and positivity identities and a physical endpoint annihilator for the rational four-spin state
\begin{equation}\label{eq:formal-state}
S=\tfrac32 I+Z_3+\tfrac12X_3X_4,\qquad
\rho_{\mathrm{rat}}=S^2/56.
\end{equation}
Its first two spins are spectators. This state is not the connected Gibbs state in Section~\ref{sec:finite-endpoint}. The generic formal support theorem has explicit grade-preservation and range premises, discharged for this rational subcase. The companions do not formalize the arbitrary-chain threshold, interpolation, primitivity, connected Gibbs exponential, interval arithmetic, or trace-distance theorem. No new Lean compilation is claimed. Lack of formalization of those arguments does not replace or invalidate their written proofs.

The supporting files provide the editable manuscript, figure code and exact plotting values, complete retained proof derivations, unchanged certificate programs, formal scope and historical receipts, a claim-to-source map, and review replay summaries. The two strong interval certificates support the displayed constants; the retained exponential-only certificate has weaker bounds and is not used for them. The source/version index separates saved manuscripts from additional web readings and identifies important inaccessible full texts. A public archival identifier has not yet been assigned.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden developed and directed the AbPh research program at EQP AI, including its prototype orchestration, research priorities, controls, and supervision. He is responsible for the presentation and publication decisions. OpenAI models contributed substantively to hypotheses, derivations and proof drafts, computational code, literature comparison, internal criticism, formalization, and writing. The present review and revision are AI scientific work, not external human peer review. This article reorganizes the retained findings; the revision adds no new scientific strengthening. Exact review and formalization scopes are recorded in the accompanying assessment.

\section*{Acknowledgments and availability}
The author acknowledges the researchers whose structural, stabilization, sampling, and matrix methods inform this work, and the contributors to Lean and mathlib. EQP AI supported prototype development and shared computational resources. Citation implies neither participation nor endorsement. The manuscript and supporting code are supplied together for review and reproducibility; a public versioned archive remains to be assigned.

\balance
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{10}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Johnson et~al.(2016)Johnson, Ticozzi, and Viola]{johnson2016}
Peter~D. Johnson, Francesco Ticozzi, and Lorenza Viola.
\newblock General fixed points of quasi-local frustration-free quantum
  semigroups: From invariance to stabilization.
\newblock \emph{Quantum Information and Computation}, 16\penalty0
  (7--8):\penalty0 657--699, 2016.
\newblock URL \url{https://arxiv.org/abs/1506.07756}.

\bibitem[Fagnola and Umanit\`a(2010)]{fagnola2010}
Franco Fagnola and Veronica Umanit\`a.
\newblock Generators of {KMS} symmetric {Markov} semigroups on
  $\mathcal{B}(h)$: Symmetry and quantum detailed balance.
\newblock \emph{Communications in Mathematical Physics}, 298:\penalty0
  523--547, 2010.
\newblock \doi{10.1007/s00220-010-1011-1}.
\newblock URL \url{https://arxiv.org/abs/0908.0967}.

\bibitem[Ding et~al.(2025)Ding, Li, and Lin]{ding2025}
Zhiyan Ding, Bowen Li, and Lin Lin.
\newblock Efficient quantum {Gibbs} samplers with {Kubo--Martin--Schwinger}
  detailed balance condition.
\newblock \emph{Communications in Mathematical Physics}, 406\penalty0
  (3):\penalty0 67, 2025.
\newblock \doi{10.1007/s00220-025-05235-3}.
\newblock URL \url{https://arxiv.org/abs/2404.05998}.

\bibitem[Schwarz(1970)]{schwarz1970}
Binyamin Schwarz.
\newblock Totally positive differential systems.
\newblock \emph{Pacific Journal of Mathematics}, 32\penalty0 (1):\penalty0
  203--229, 1970.
\newblock URL \url{https://msp.org/pjm/1970/32-1/pjm-v32-n1-p20-p.pdf}.

\bibitem[Chen et~al.(2025{\natexlab{a}})Chen, Kastoryano, and
  Gily\'en]{chen2025exact}
Chi-Fang Chen, Michael~J. Kastoryano, and Andr\'as Gily\'en.
\newblock An efficient and exact noncommutative quantum {Gibbs} sampler,
  2025{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2311.09207}.

\bibitem[Chen et~al.(2025{\natexlab{b}})Chen, Kastoryano, Brand\~ao, and
  Gily\'en]{chen2025thermal}
Chi-Fang Chen, Michael Kastoryano, Fernando G. S.~L. Brand\~ao, and Andr\'as
  Gily\'en.
\newblock Efficient quantum thermal simulation.
\newblock \emph{Nature}, 646:\penalty0 561--566, 2025{\natexlab{b}}.
\newblock \doi{10.1038/s41586-025-09583-x}.
\newblock URL \url{https://www.nature.com/articles/s41586-025-09583-x}.

\bibitem[Scandi and Alhambra(2025)]{scandi2025}
Matteo Scandi and {\'A}lvaro~M. Alhambra.
\newblock Thermalization in open many-body systems and {KMS} detailed balance,
  2025.
\newblock URL \url{https://arxiv.org/abs/2505.20064}.

\bibitem[Bergamaschi and Chen(2026)]{bergamaschi2026}
Thiago Bergamaschi and Chi-Fang Chen.
\newblock Fast mixing of quantum spin chains at all temperatures, 2026.
\newblock URL \url{https://arxiv.org/abs/2510.08533}.

\bibitem[Carlen et~al.(2025)Carlen, Huse, and Lebowitz]{carlen2024}
Eric~A. Carlen, David~A. Huse, and Joel~L. Lebowitz.
\newblock Stationary states of boundary driven quantum systems: Some exact
  results.
\newblock \emph{Physical Review A}, 111:\penalty0 012210, 2025.
\newblock \doi{10.1103/PhysRevA.111.012210}.
\newblock URL \url{https://arxiv.org/abs/2408.06887}.

\bibitem[Guo et~al.(2025)Guo, Hart, Chen, Friedman, and Lucas]{guo2025}
Jinkang Guo, Oliver Hart, Chi-Fang Chen, Aaron~J. Friedman, and Andrew Lucas.
\newblock Designing open quantum systems with known steady states: {Davies}
  generators and beyond.
\newblock \emph{Quantum}, 9:\penalty0 1612, 2025.
\newblock \doi{10.22331/q-2025-01-28-1612}.
\newblock URL \url{https://arxiv.org/abs/2404.14538}.

\end{thebibliography}
\clearpage
\onecolumn
\appendix
\section{Proof of the sharp support threshold}\label{app:threshold-proof}
\subsection{Positivity reduces the lower bound to imaginary-time support}
Let $\mathcal W_R$ be the linear span of the Pauli strings whose nonidentity support
fits into some interval of at most $R$ sites, including the identity. An
individual jump must lie in one $\mathcal A_X$; membership in the larger
linear space $\mathcal W_R$ alone would be insufficient. Recall thermal reversal
$j_\beta$ from \eqref{eq:jdef}. Let $Q_R$ be the orthogonal projection
onto $\mathcal W_R^\perp$ in normalized Hilbert--Schmidt inner product, and let $P_R$
be its vectorized projection. Use
$|A\rangle=(A\otimes I)|\Omega\rangle$, with $|\Omega\rangle$ normalized,
and $J(\Phi)=(\Phi\otimes\mathrm{id})(|\Omega\rangle\langle\Omega|)$.
The KMS adjoint of a gain map has jump $j_\beta(L_\alpha)$.
Every remaining term is left or right multiplication, whose Choi matrix
has $|I\rangle$ on one side. Double compression therefore gives
\begin{equation}\label{threshold_choi}
\begin{aligned}
 &P_RJ(\mathcal L^\sharp-\mathcal L)P_R\\
 &\quad=\sum_\alpha
  |Q_Rj_\beta(L_\alpha)^\dagger\rangle
  \langle Q_Rj_\beta(L_\alpha)^\dagger|\succeq0.
\end{aligned}
\end{equation}
The original gain terms disappear because each jump is interval-local.
Under KMS symmetry the left side is zero, so positivity forces
$j_\beta(L_\alpha)\in \mathcal W_R$ separately for every jump. No
term-by-term stationarity assumption has entered.

\begin{lemma}[Imaginary-time support obstruction]\label{threshold_lem_support}
If $N\ge2R$, $X$ is an interval of at most $R$ sites and $t\ne0$ is real,
then
\begin{equation}\label{threshold_support_implication}
 A\in\mathcal A_X,\qquad e^{tH}Ae^{-tH}\in \mathcal W_R
 \quad\Longrightarrow\quad A\in\mathbb C I.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Propagator and support coordinates.}
Introduce the Jordan--Wigner Majoranas
\[
 \gamma_{2j-1}=Z_1\cdots Z_{j-1}X_j,\qquad
 \gamma_{2j}=Z_1\cdots Z_{j-1}Y_j.
\]
With $g_{2j-1}=h_j$ and $g_{2j}=J_j$,
\begin{equation}\label{threshold_majorana_matrix}
\begin{aligned}
 H&=-i\sum_{a=1}^{2N-1}g_a\gamma_a\gamma_{a+1},\\
 [H,\gamma_b]&=\sum_aM_{ab}\gamma_a,\\
 M_{a,a+1}&=-2ig_a,\qquad M_{a+1,a}=2ig_a.
\end{aligned}
\end{equation}
A diagonal phase gauge makes $M$ a real symmetric Jacobi matrix with
strictly positive off-diagonal entries. For $t>0$ its exponential is
strictly totally positive, a classical Jacobi-flow property
\cite{schwarz1970}. To see the needed fact directly, the additive compound
on ordered $q$-subsets is the matrix for nearest-neighbor particle moves
along a path. Its off-diagonal entries are nonnegative and its configuration
graph is connected. Its exponential has positive entries, which are the
ordered $q\times q$ minors of the gauged exponential. A staggered sign
gauge handles $t<0$. Undoing these diagonal gauges multiplies each minor
by a nonzero scalar. Thus every ordered square minor of $K=e^{tM}$, and
also every entry of $K^{-1}$, is nonzero in the original Majorana basis.
Conjugation preserves Majorana degree; its coefficient map in degree $q$
is $\bigwedge^qK$.

Majorana monomials are mutually orthogonal for \eqref{eq:hs}, and each is
a Pauli string up to phase. Membership in $\mathcal W_R$ can therefore
be tested coefficient by coefficient, separately in each parity and grade.
For a covector $r$, contraction $\iota_r$ on the exterior algebra is
specified by $\iota_r(1)=0$ and
\[
 \iota_r(v\wedge a)=r(v)a-v\wedge\iota_r(a).
\]

\emph{Even local operators.}
Enlarge $X$ to length $R$ and put $m=2R$. Let $I$ be its $m$ input modes
and let $a_p\in\bigwedge^p\mathbb C^m$ be a component of even degree
$p\ge2$. For $j=1,\ldots,R$, let $F_j$ consist of output modes on sites
$1,\ldots,j-1$, let $L_j$ be the two modes on site $j$, and let $S_j$
consist of the modes on sites $j+R,\ldots,2R$. Here
$|F_j|=2(j-1)$ and $|S_j|=2(R-j+1)$, so the $m$ rows
$K_{F_j\cup S_j,I}$ form a covector basis by the minor property.
Suppose inductively that contraction with every $K_{\ell,I}$,
$\ell\in F_j$, annihilates $a_p$, and let $E_j$ be the common kernel
of these covectors. Then
$a_p\in\bigwedge^pE_j$, and the $S_j$ rows restrict to a basis of $E_j^*$.
If $\dim E_j<p$, the component is zero. Otherwise all output coefficients
with one mode in $L_j$ and $p-1$ modes in $S_j$ vanish: their Pauli strings
have a nonidentity factor at site $j$ and at a site at least $j+R$, so
cannot fit into an interval of $R$ sites. Since the $S_j$ rows form
a dual basis, these equations say that contraction with each $L_j$ row
also annihilates $a_p$. The induction begins with $F_1=\varnothing$ and
ends with all $m$ independent rows on sites $1,\ldots,R$ annihilating
$a_p$. Hence $a_p=0$.

\emph{Odd local operators.}
Write $X=[a,a+R-1]$, $f=2(a-1)$,
$F=\{1,\ldots,f\}$ and $I=\{f+1,\ldots,f+m\}$. An odd local spin
operator has components
\begin{equation}\label{threshold_odd_prefix}
 b_q=e_F\wedge a_p,\qquad q=f+p,
 \qquad p\in\{1,3,\ldots,m-1\},
\end{equation}
where $e_F=e_1\wedge\cdots\wedge e_f$; harmless monomial phases are
absorbed into $a_p$. This fixed prefix cannot be omitted. Any allowed
odd degree-$q$ output monomial has a prefix of length $2b$ and internal
odd degree $p'\le m-1$, so $q=2b+p'$. Consequently, if $q\ge m+1$ it
contains mode $1$, and every allowed monomial has largest mode at most
$q+m-1$. The alternatives $q\ge m+1$ and $q\le m-1$ exhaust
odd $q$, since $m$ is even.

First suppose $X$ is interior, so $f>0$ and $f+m<2N$. If $q\ge m+1$,
the output $b'_q=(\bigwedge^qK)b_q$ satisfies $e_1\wedge b'_q=0$.
Pulling back gives $(K^{-1}e_1)\wedge b_q=0$. But $b_q$ uses only modes
$1,\ldots,f+m$, whereas $K^{-1}e_1$ has a nonzero component outside
that space. Wedge multiplication is therefore injective on its exterior
algebra, and $b_q=0$.

The other possibility is $q\le m-1$. Since $2N\ge2m$, choose an excluded
output row $z>q+m-1$. Its contraction gives
\[
 \iota_{K_{z,\cdot}}(e_F\wedge a_p)=0.
\]
The terms that delete distinct prefix modes, and the terms contracting
internal modes, have different occupied-prefix patterns. For any
$k\in F$, projection onto the pattern missing precisely $k$ gives
$\pm K_{z,k}e_{F\setminus\{k\}}\wedge a_p=0$.
Since $K_{z,k}\ne0$, it follows that $a_p=0$.

At the left boundary $f=0$ and $q=p\le m-1$. There are
$k=2N-(p+m-1)\ge m-p+1$ excluded suffix rows. Their restrictions to
$I$ have rank $\min(k,m)$, so their common kernel has dimension at most
$p-1$. All their contractions annihilate $a_p$, placing it in the
$p$th exterior power of that kernel; hence it is zero. Spin reflection
preserves interval support and $\mathcal W_R$; with the reversed nonzero
couplings, the same argument handles the right boundary. The scalar even
component is the only survivor.
\end{proof}

Apply Lemma~\ref{threshold_lem_support} with $A=L_\alpha^\dagger$ and
$t=-\beta/2$ after \eqref{threshold_choi}. Every jump is scalar, so the
generator is purely coherent. Unitality and KMS symmetry imply
$\rho_\beta$-stationarity; hence $[G,\rho_\beta]=0$. Its commutator
then is KMS antisymmetric as well as symmetric and must vanish. This
proves the lower bound in Theorem~\ref{threshold_thm_sharp}.

\subsection{An endpoint interpolation gives the matching primitive jump}
The boundary case has a useful dimension interpretation. Let
$V_m=\operatorname{span}_{\mathbb C}\{\gamma_1,\ldots,\gamma_m\}$,
where $1\le m\le2N$, and set $K_\beta=e^{-\beta M/2}$.
Thermal reversal acts on Majorana coefficient columns as
$z\mapsto K_\beta\overline z$. Consequently,
\begin{equation}\label{threshold_boundary_intersection}
 \dim_{\mathbb C}\bigl(V_m\cap j_\beta(V_m)\bigr)
   =\max\{0,2m-2N\}.
\end{equation}
Indeed, membership in the intersection is the condition that the outside
rows of $K_\beta\overline z$ vanish for $z$ supported in the first $m$
coordinates. The cross block has rank $\min\{m,2N-m\}$ by the nonzero
minors just proved, so the kernel has the stated dimension. The
intersection is $j_\beta$-stable. For any nonzero $A$ in it, at least one
of $A+j_\beta(A)$ and $i(A-j_\beta(A))$ is a nonzero self-dual vector.
Thus an $R$-spin boundary block, which contains $m=2R$ Majoranas, admits
such a vector precisely when $R>N/2$.

This count explains boundary existence. To obtain primitivity, we will
choose a self-dual jump whose modular orbit contains every Majorana.
The same cross-block support test will define the endpoint kernel in
Appendix~\ref{app:fourspin-proof}; positivity then turns that kernel into
a constraint on all comparison covariances.

The one-Majorana matrix $M$ in \eqref{threshold_majorana_matrix} has simple
spectrum, and every eigenvector has nonzero endpoint component: either
assertion follows from the irreducible tridiagonal eigenvector recurrence.
Alternating signs conjugate its real Jacobi gauge to its negative, and
\[
 \det M=(-1)^N\prod_{j=1}^N(2|h_j|)^2\ne0.
\]
Its eigenvalues are therefore distinct pairs $\pm\lambda_j$, with
$\lambda_j>0$. No nondegeneracy assumption on many-body energy gaps is
needed.

\begin{lemma}[Thermal interpolation]\label{threshold_lem_interpolation}
For distinct positive $\lambda_1,\ldots,\lambda_N$ and $t>0$, there is a
unique real polynomial $P_t$ of degree at most $N$ satisfying
\begin{equation}\label{threshold_interpolation}
\begin{gathered}
 P_t(0)=1,\qquad e^{t\lambda_j}P_t(\lambda_j)=P_t(-\lambda_j),\\
 j=1,\ldots,N.
\end{gathered}
\end{equation}
Its degree is $N$, and it is nonzero at every signed spectral node.
\end{lemma}
\begin{proof}
We use an elementary exponential-polynomial zero count. If $p,q$ have
degree at most $k$, a nonzero $p(x)+e^{tx}q(x)$ has at most $2k+1$
distinct real zeros. If $q\ne0$, differentiation $k+1$ times leaves
$e^{tx}(D+t)^{k+1}q(x)$, whose polynomial factor is nonzero and has degree
at most $k$; repeated Rolle's theorem proves the claim. If $q=0$ the
ordinary polynomial bound suffices. A nonzero real or imaginary part
extends the result to complex coefficients.

The $N$ homogeneous conditions in \eqref{threshold_interpolation} have a
nonzero real solution of degree at most $N$. Such a solution cannot have
$P(0)=0$: writing $P(x)=xQ(x)$ would make
$e^{tx}Q(x)+Q(-x)$ vanish at all $2N$ signed nodes, contrary to the bound
with $k=N-1$. These auxiliary exponential polynomials cannot be
identically zero unless the underlying polynomial is zero. Evaluation
at zero is therefore injective on the solution space, which must be one
dimensional. This proves existence and uniqueness of the normalization.
If $\deg P<N$, the same bound applied to $e^{tx}P(x)-P(-x)$ is violated.
Finally, a spectral zero forces the opposite zero. For $N\ge2$, division
by $x^2-\lambda_j^2$ leaves degree at most $N-2$ and $2N-2$ signed
interpolation nodes, again violating the zero count. For $N=1$, a pair
of roots already exceeds the degree.
\end{proof}

For an explicit construction, write $P_t(x)=\sum_{k=0}^N c_kx^k$.
Dividing each interpolation equation by $e^{t\lambda_j}+1$ gives the
finite real linear system
\begin{equation}\label{threshold_coefficient_system}
\begin{aligned}
 &\sum_{\substack{0\le k\le N\\ k\ \mathrm{odd}}}c_k\lambda_j^k\\
 &\quad=-\tanh(t\lambda_j/2)
   \sum_{\substack{0\le k\le N\\ k\ \mathrm{even}}}c_k\lambda_j^k,
\end{aligned}
\end{equation}
with $c_0=1$ and $j=1,\ldots,N$. Its nonsingularity follows from
Lemma~\ref{threshold_lem_interpolation}.

Take $t=\beta/2$ and define
\begin{equation}\label{threshold_boundary_jump}
 L_\beta=P_t(\operatorname{ad}_H)(\gamma_1).
\end{equation}
The triangular path recurrence gives
\[
 \operatorname{span}\{e_1,Me_1,\ldots,M^Ne_1\}
   =\operatorname{span}\{e_1,\ldots,e_{N+1}\}.
\]
The $e_{N+1}$ coefficient of $M^Ne_1$ is a nonzero product of couplings.
Since $\deg P_t=N$, the last nonzero Majorana mode of the jump is $N+1$, hence it has exact
spin range $\lfloor N/2\rfloor+1$. Dagger changes the sign of
$\operatorname{ad}_H$ on a Hermitian starting observable. Thus
\eqref{threshold_interpolation} gives
\begin{equation}\label{threshold_jump_selfduality}
 j_\beta(L_\beta)
 =e^{-t\operatorname{ad}_H}P_t(-\operatorname{ad}_H)(\gamma_1)
 =L_\beta.
\end{equation}
Every spectral component is nonzero by the endpoint recurrence and
Lemma~\ref{threshold_lem_interpolation}. The jump is cyclic for
$\operatorname{ad}_H$ on the full linear Majorana space for every
$\beta>0$.

\subsection{Known KMS completion and the fixed-algebra proof}
For a thermally self-dual jump, the established KMS structure and coherent
completion \cite{fagnola2010,ding2025} give
\begin{equation}\label{threshold_completion}
\begin{gathered}
 D_L=L_\beta^\dagger L_\beta,\\
 G=\frac{i}{2}\tanh\!\left(\frac{\beta}{4}
                    \operatorname{ad}_H\right)(D_L).
\end{gathered}
\end{equation}
This Hermitian $G$ is the actual coherent term in
\eqref{eq:model-L}. The gain map is KMS self-adjoint by
\eqref{threshold_jump_selfduality}, and the remaining symmetry condition
is the Sylvester equation
\begin{equation}\label{threshold_sylvester}
 G\rho_\beta^{1/2}+\rho_\beta^{1/2}G
   =\tfrac{i}{2}(D_L\rho_\beta^{1/2}-\rho_\beta^{1/2}D_L),
\end{equation}
which \eqref{threshold_completion} solves. The resulting unital generator
is KMS self-adjoint, and hence preserves $\rho_\beta$.

For completeness, the connection from cyclicity to primitivity uses
modular invariance of the fixed algebra. Let $\mathcal F$ be the fixed
observables. Schwarz's inequality and the faithful invariant state imply
$T_s(A^\dagger A)=A^\dagger A$ for each $A\in\mathcal F$ and every
$s\ge0$. The multiplicative-domain criterion then makes $\mathcal F$ an
ordinary unital $*$-algebra. The carr\'e-du-champ identity, applied also
to $A^\dagger$, gives
\begin{equation}\label{threshold_fixed_algebra}
 \mathcal F=\{G,L_\beta,L_\beta^\dagger\}'.
\end{equation}
Indeed the identity is
$\mathcal L(A^\dagger A)-\mathcal L(A^\dagger)A-A^\dagger\mathcal L(A)
 =[L_\beta,A]^\dagger[L_\beta,A]$.

The Ces\`aro expectation onto $\mathcal F$ is
$\rho_\beta$-preserving and $\mathcal F$-bimodular. This is the
finite-dimensional setting of Takesaki's conditional-expectation criterion,
as stated in Johnson--Ticozzi--Viola's Theorem~3 \cite{johnson2016}. Explicitly, write
$\mathcal F=\bigoplus_a[\mathcal B(\mathcal H_a)\otimes I_{\mathcal K_a}]$.
Bimodularity makes the expectation kill off-diagonal blocks and act on
each diagonal block as $\mathrm{id}\otimes\varphi_a$ for a state
$\varphi_a$. State preservation forces
$\rho_\beta=\bigoplus_a(\sigma_a\otimes\tau_a)$, with faithful factors.
Consequently both $\mathcal F$ and $\mathcal F'$ are invariant under
$A\mapsto\rho_\beta^{is}A\rho_\beta^{-is}$. This does not assert modular
covariance of the generator.

Since $L_\beta\in\mathcal F'$, its entire modular orbit lies in
$\mathcal F'$. Differentiating that orbit, and using
$\log\rho_\beta=-\beta H-\log\Tr(e^{-\beta H})I$ with $\beta>0$,
puts all iterated commutators with $H$ in $\mathcal F'$. Cyclicity
therefore puts every Majorana in $\mathcal F'$, and these generate the
full matrix algebra. Thus $\mathcal F=\mathbb CI$.
KMS self-adjointness makes the generator diagonalizable with real
spectrum; unital complete positivity puts that spectrum in
$(-\infty,0]$. The zero eigenspace is exactly $\mathbb CI$, so the dual
semigroup converges from every state to $\rho_\beta$. This proves the
upper bound and completes Theorem~\ref{threshold_thm_sharp}.

\clearpage
\section{Proof and certificate of the four-spin separation}\label{app:fourspin-proof}
\subsection{An annihilator for every exact endpoint covariance}

Direct Clifford commutation gives
\begin{equation}\label{eq:fourspin-commutator}
 -\frac12[H,B_j]=B_{j-1}+B_{j+1},
\end{equation}
with absent boundary terms omitted. The finite-matrix differential equation for $e^{-\beta H/2}A e^{\beta H/2}$ therefore gives, on degree one,
\begin{equation}\label{eq:fourspin-phase}
 j_\beta\left(\sum_j z_jB_j\right)
   =\sum_j(ED\overline z)_jB_j.
\end{equation}
The dagger phase $D$ is essential. The cross block of $E$ alone is not the physical support test. Quadratic commutation and dagger preserve Majorana grade, so the degree-one projection $\pi_1$ commutes with $j_\beta$.

Let $\mathsf E_{\mathrm L}$ and $\mathsf E_{\mathrm R}$ be the centered left and right endpoint operator spaces. For $V\in\mathcal C_{\mathrm{end}}(\beta)$, a positive decomposition $V=\sum_\alpha|L_\alpha\rangle\langle L_\alpha|$ gives
\[
 \operatorname{ran}V=\operatorname{span}\{L_\alpha\}_\alpha
 \subseteq\mathsf E_{\mathrm L}+\mathsf E_{\mathrm R}.
\]
The covariance equation and invertibility of $J_\beta$ make this range $j_\beta$-stable. This uses symmetry of the total covariance, without requiring either endpoint contribution to be invariant separately.

The degree-one projection of the left endpoint space is
$\mathsf L_1=\operatorname{span}\{B_1,\ldots,B_6\}$. The right endpoint space has zero degree-one projection: every $\gamma_j$ has a nonidentity Pauli factor on spin $1$, whereas every right endpoint operator is identity there. Consequently
\[
 \pi_1\operatorname{ran}V\subseteq
 \mathsf U:=\mathsf L_1\cap j_\beta(\mathsf L_1).
\]
Indeed both $\pi_1x$ and $j_\beta\pi_1x=\pi_1j_\beta x$ lie in $\mathsf L_1$ for $x\in\operatorname{ran}V$. The intersection $\mathsf U$ is complex linear and $j_\beta$-stable because $j_\beta$ is an antilinear involution.

Identify $\mathsf L_1$ with $\C^6$ in the displayed orthonormal basis and define
\begin{equation}
 B=(ED)_{\{7,8\},\{1,\ldots,6\}},\qquad
 \mathsf U=\ker_{\C}B.
\end{equation}
The reality of $B$ makes $B\overline z=0$ equivalent to $Bz=0$, giving the kernel description despite the conjugation in \eqref{eq:fourspin-phase}. Let $Q$ be the full-space orthogonal projection onto the row space of $B$ in $\mathsf L_1$, extended by zero on $\mathsf L_1^\perp$. Then
\begin{equation}\label{eq:fourspin-annihilator}
 QV=VQ=0\qquad(V\in\mathcal C_{\mathrm{end}}(\beta)).
\end{equation}
No individual comparison jump has been assumed to be degree one.

\subsection{Witness identities and distance}

Since $DA_8D=-A_8$, one has $DFD=-F$ and $E(I-F)=I+F$. As $Da=a$, these imply $EDu=u$. Bipartite parity gives $u_7=0$ and $v_5=1$. Hence $v$ is left supported and $\|v\|_2^2\ge1$. The removed tail satisfies
\begin{equation}\label{eq:fourspin-residual}
 EDv-v=h(I+E)e_8=:\delta.
\end{equation}
Writing $n^2=v^Tv$, the covariance defect can therefore be evaluated without subtracting nearly equal matrix norms:
\begin{equation}\label{eq:fourspin-defect-sos}
 \|W_\beta-\mathcal J_\beta(W_\beta)\|_F^2
 =\frac{\sum_{i,j}(v_i\delta_j+\delta_i v_j+\delta_i\delta_j)^2}{n^4}.
\end{equation}

The pivot $C=B_{\{1,2\},\{5,6\}}$ is nonsingular by the path-exponential argument of Appendix~\ref{app:threshold-proof}: its determinant is minus the strictly positive ordered minor $\det E_{\{7,8\},\{5,6\}}$. Hence $B$ has rank two and $\dim_{\C}\mathsf U=4$. The interval certificate encloses the inverse quantitatively. With $\widehat B=C^{-1}B$ and $v_{\mathrm L}=(v_1,\ldots,v_6)^T$, the last two columns of $\widehat B$ are exactly $I_2$. Put $r=\widehat Bv_{\mathrm L}$. Then
\begin{equation}\label{eq:fourspin-ell}
 \ell:=\|Q(v/n)\|_2^2
 =\frac{r^T(\widehat B\widehat B^T)^{-1}r}{n^2}\ge\frac34.
\end{equation}
Here $Q$ measures the component excluded by every exactly invariant endpoint covariance.

Put $w=v/n$ and $W=W_\beta$, so $\ell=\|Qw\|_2^2$. For every positive $V$ annihilated by $Q$, positivity gives
$\langle w,Vw\rangle\le(1-\ell)\operatorname{Tr}V$.
Testing trace norm against the Hermitian contraction $2W-I$ yields
\begin{equation}
 \|W-V\|_1\ge1+(2\ell-1)\operatorname{Tr}V.
\end{equation}
When $\ell>1/2$, every nonzero $V$ has distance greater than one. Zero belongs to the exact cone, proving \eqref{eq:fourspin-distance} and uniqueness.

For $\operatorname{Tr}V=1$ and $\ell<1$, decompose $w=\sqrt{1-\ell}\,p+\sqrt\ell\,q$ with orthonormal $p\in\ker Q$ and $q\perp\ker Q$. Pinching onto $\operatorname{span}\{p,q\}$ and its complement, and setting $t=\langle p,Vp\rangle\in[0,1]$, gives
\begin{equation}
 \begin{aligned}
 \|W-V\|_1&\ge\sqrt{(1-t)^2+4\ell t}+1-t\\
 &\ge2\sqrt\ell.
 \end{aligned}
\end{equation}
The last minimum occurs at $t=1$. If $\ell=1$, the ranges of $W$ and $V$ are orthogonal and their trace-norm distance is two, so the same bound holds. Equation~\eqref{eq:fourspin-fixed-noise} follows. Equality for this larger support cone is not asserted for the smaller thermal cone. To show the latter is nonempty, recall that $\mathsf U$ has complex dimension four and is $j_\beta$-stable. For nonzero $x\in\mathsf U$, at least one of $x+j_\beta x$ and $i(x-j_\beta x)$ is nonzero and $j_\beta$-fixed. Its normalized rank-one covariance is an admissible trace-one comparator.

Finally, put $L_{\mathrm g}=\sum_j u_jB_j/\|u\|_2$ and
$W_{\mathrm g}=|L_{\mathrm g}\rangle\langle L_{\mathrm g}|$.
Because $EDu=u$, this covariance is exactly invariant. Since $v\perp e_8$,
\begin{equation}\label{eq:fourspin-tail}
 \|W_\beta-W_{\mathrm g}\|_1^2=\frac{4h^2}{n^2+h^2}.
\end{equation}
The interval certificate gives the upper bound $1/10000$, proving \eqref{eq:fourspin-global}.

\subsection{What the certificate establishes}

Figure~\ref{fig:interval-bounds} displays the resulting cellwise enclosures.
The primary certificate partitions $[1/5,1/2]$ into $600$ adjacent closed cells of width $1/2000$ and uses outward dyadic arithmetic with denominator $2^{80}$. On a cell with upper endpoint $b$, $\|A_8\|\le2$ gives the Taylor remainder bounds
\begin{equation}\label{eq:fourspin-tails}
 r_E=\frac{(2b)^{25}}{25!(1-2b/26)},\qquad
 r_F=\frac{b^{33}}{1-b^2}
\end{equation}
for exponential degree $24$ and hyperbolic-tangent degree $31$, respectively. The latter follows from the tangent coefficient recurrence, which bounds each coefficient by one, together with $\|A_8/2\|\le1$. Exact parity zeros are imposed algebraically. The certificate encloses $C^{-1}$ and $(\widehat B\widehat B^T)^{-1}$, together with \eqref{eq:fourspin-defect-sos}, \eqref{eq:fourspin-ell}, and \eqref{eq:fourspin-tail}, on every cell.

Acceptance compares the saved exact rational endpoints with $3/4$, $(3/200)^2$, and $(1/100)^2$; no rounded decimal enters a pass decision. A second implementation, using $300$ cells and $90$-bit dyadic arithmetic with independently generated series coefficients, proves the same rounded bounds. A third exponential-only implementation has weaker enclosures, proving defect at most $17/1000$ and global distance at most $11/1000$; it is not evidence for the stronger constants. The retained scripts, exact bounds, full analytic derivations, and replay instructions accompany the manuscript. Their trust base is ordinary arithmetic software and the stated analytic enclosures, distinct from the supplied partial Lean evidence.

\end{document}